\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,graphicx,fancyhdr}
\usepackage{tikz,caption}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,47,72}
\definecolor{acc}{RGB}{0,101,100}
\definecolor{warm}{RGB}{165,70,22}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=acc,urlcolor=acc,
pdftitle={Eleven separated vertices in a homogeneous mono-unstable polyhedron},
pdfauthor={Liuning Peng},pdfsubject={A robust lower bound from volume moments}}
\newcommand{\byline}{Liuning Peng}
\newcommand{\stage}{Preprint}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\vol}{\mathop{\mathrm{vol}}}
\newcommand{\tr}{\mathop{\mathrm{tr}}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tol}{\delta}
\newcommand{\smallgap}{\tfrac{1}{20\,000\,000}}
\newcommand{\sep}{\tfrac{1}{260\,000\,000}}

\newcommand{\one}{\mathbf{1}}

\newcommand{\newpart}[1]{\clearpage\section{#1}}
\newcommand{\runin}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\prog}[1]{\texttt{#1}}
\begin{document}
\thispagestyle{first}
\noindent{\color{acc}\sffamily\bfseries\small\MakeUppercase{\stage}\hfill DISCRETE GEOMETRY}\par
\vspace{4pt}\hrule\vspace{13pt}
{\noindent\color{ink}\LARGE\bfseries Eleven separated vertices in a homogeneous\\[3pt]
mono-unstable polyhedron\par}
\medskip\noindent{\large\byline}\quad \href{https://orcid.org/0009-0004-2819-1782}{\small ORCID 0009-0004-2819-1782}\par
\medskip
\begin{abstract}
\noindent
A homogeneous convex polyhedron in three dimensions is mono-unstable if the distance to its volume centroid has exactly one strict local maximum on the boundary. We prove by integer certificates that such a polyhedron has at least eleven vertices. The proof gives a uniform separation estimate even for a polyhedron with arbitrarily many vertices. Eleven vertices, including the unique unstable one, can be chosen so that each pairwise difference lies outside the difference body scaled by $1/260\,000\,000$. The quantitative step is a directed cut inequality for polytopes with at most ten vertices. It tolerates simultaneous errors in the reference point and the directional derivatives. We establish it by combining tetrahedral volume moments from several apices, separating the second moments along and normal to a farthest radius. Shared multipliers retain the full spatial blocking inequalities, including ties. Two exact verifiers check a covering of all 719 rooted tree types. With known fourteen-vertex examples the minimum lies between eleven and fourteen.
\end{abstract}

\section{The vertex problem}

Throughout, $K\subset\R^3$ is a compact full-dimensional convex polytope with uniform volume centroid $g$. Its vertices are its extreme points. A strict local maximum of $\|x-g\|$ on $\partial K$ is called unstable. Let $V_U$ be the least number of vertices of a polytope with exactly one such point. The distinction between the mass of a solid and masses placed at the vertices matters here. The latter model already has a sharp eleven-vertex theorem \cite{point}.

\begin{theorem}\label{t:main}
If $K$ is mono-unstable, there are eleven vertices, one of them the unstable vertex, such that every two distinct selected vertices $u,v$ satisfy
\[
                     u-v\notin \sep(K-K).
\]
In particular $11\le V_U\le14$.
\end{theorem}

The lower bound is computer-assisted. We use the integer data of the earlier ten-label exclusion \cite{data}. Here we extract a simultaneous perturbation bound from those data and use it to prove separation in the intrinsic norm with unit ball $K-K$. The upper bound is due to Mattioni \cite{mat} and \href{https://doi.org/10.5281/zenodo.25026527}{R. Patel (Zenodo, 2026)}. Section~\ref{s:end} includes an exact check of one of them. Existence with eleven, twelve or thirteen vertices remains undecided here.

\newpart{A directed cut and its geometric consequences}\label{s:cut}

Choose a reference point $c\in\R^3$. Write $v_i=P_i-c$ for the vertices relative to $c$, $R=\max_i\norm{v_i}$, and fix any farthest label $0$. Put
\[
  q_{ij}=v_i\cdot(v_i-v_j), \qquad \tol=\smallgap .
\]
Here $2q_{ij}$ is the initial rate of \emph{decrease} of squared distance along the segment parametrized from $P_i$ to $P_j$ in unit time.

\begin{theorem}[Uniform cut]\label{t:cut}
If $K$ has at most ten vertices and $\norm{g-c}\le\tol R$, some nonempty set $S$ of vertices excluding the chosen farthest vertex satisfies
\begin{equation}\label{eq:cut}
                   q_{ij}>\tol R^2\qquad(i\in S,\ j\notin S).
\end{equation}
The comparison is over all pairs, including nonedges.
\end{theorem}

We prove this theorem in Sections~\ref{s:trees}--\ref{s:check}. At a vertex $i$ the exact increment towards $j$ is
\begin{equation}\label{eq:increment}
 -2t q_{ij}+t^2\norm{v_i-v_j}^2\qquad (0\le t\le1).
\end{equation}
In particular $q_{ij}=0$ on an incident edge prevents a local maximum. Conversely, if $q_{ij}>0$ at every incident edge, the same strict derivative sign holds on the tangent cone away from zero, since edge rays generate it. Compactness of the unit section makes the sign uniform, giving a strict local maximum. A nonvertex lies inside a boundary segment and cannot be a local maximum by strict convexity of squared distance.

For $\norm{g-c}\le\tol R$ the root and a farthest vertex within $S$ are distinct strict local maxima. Indeed any comparison within either maximizing set against a different point of no larger radius gives $2q_{ij}\ge\norm{v_i-v_j}^2>0$. Comparisons from $S$ to its complement use \eqref{eq:cut}. This also applies to a nonnegative mass density $f$ normalized to have mean one under uniform probability $\nu$ on $K$, provided $\int |f-1|\,d\nu\le\tol$. For its centroid $c$ we have $g-c=\int(x-c)(1-f)\,d\nu$.

\begin{proof}[Proof of Theorem~\ref{t:main} from Theorem~\ref{t:cut}]
Translate $g$ to zero and take $R$ at the unique unstable vertex. Set $\varepsilon=\tol/13$. Starting with this vertex, choose a maximal subset satisfying the separation condition. Suppose it has at most ten points, with convex hull $L$. Every vertex of $K$ differs from a selected representative by an element of $\varepsilon(K-K)$, of Euclidean norm at most $2\varepsilon R$.

For any vertex $v$, cone a boundary triangulation from $v$. The volume-weighted sum of the tetrahedron vertex sums is zero, so $-v\in3K$. Thus $-K\subseteq3K$ and $K\subseteq L+4\varepsilon K$. Taking support functions gives $(1-4\varepsilon)K\subseteq L$. In particular $L$ is full-dimensional.

\clearpage
The omitted volume fraction $\alpha$ is at most $1-(1-4\varepsilon)^3\le12\varepsilon$. Subtracting its first moment gives
\[
            \norm{g_L}\le\frac{\alpha R}{1-\alpha}<\tol R .
\]
Apply the cut theorem to $L$ with $c=0$ and the original farthest vertex. Every selected vertex is extreme in $L$. Assign each selected vertex to itself and lift the cut to all vertices according to their representatives. If $u',v'$ represent $u,v$, then
\[
 \big|u\cdot(u-v)-u'\cdot(u'-v')\big|
 \le \norm{u-u'}\norm{u-v}+\norm{u'}(\norm{u-u'}+\norm{v-v'})
 \le 8\varepsilon R^2 .
\]
Since $8\varepsilon<\tol$, all comparisons leaving the lifted set remain strictly positive. A farthest vertex within it is a second strict maximum, a contradiction. The upper bound follows from the control in Section~\ref{s:end}.
\end{proof}

\section{Rooted trees and volume moments}\label{s:trees}

Draw an arrow $i\to j$ between distinct labels whenever $q_{ij}\le\tol R^2$. If any vertex cannot reach 0, all such vertices form the cut in Theorem~\ref{t:cut}. Otherwise choose for each nonroot a first step of a shortest path to 0. This gives a rooted tree, with no monotonicity assumption on the radii. For exact weak blocking, \eqref{eq:increment} already implies strict growth of radius along the arrow. Allowing errors makes the shortest-path argument necessary.

We therefore exclude every rooted tree with parent map $p$ satisfying
\begin{equation}\label{eq:weak}
 v_i\cdot(v_i-v_{p(i)})\le \tol R^2\quad(i\ne0),\qquad
 \|g-c\|\le \tol R,\qquad \|v_i\|\le R=\|v_0\|.
\end{equation}
For fewer than ten vertices add copies of the root as children of the root. These arrows have $q=0$. Every fan of a true label uses true vertices only. A copied apex uses the root fan with that label substituted for the original root. This reduction preserves the hypotheses and all identities below. No perturbation or minimal counterexample assumption is required.

\runin{Relation to earlier work}
Boz\'oki, Domokos, Papp and Reg\H{o}s (\href{https://arxiv.org/abs/2401.17906}{arXiv:2401.17906}) proved a lower bound of seven vertices via shadowing trees and quadratic certificates. R. Flassig (\href{https://doi.org/10.5281/zenodo.25132848}{Zenodo, 2026}, \href{https://github.com/batmanvane/mono-unstable-lower-bounds/tree/07cebbff49bbc829a8fd697e253ff3e94b3c9d38}{revision 07cebbf}) reports bounds of eight vertices and seven faces via vertex cones and weight simplices. The tree lemma there uses a strictly positive ascent dot product. Equation~\eqref{eq:increment} allows zero. For example the centered tetrahedron
\[
 (1,0,0),\quad(1,1,0),\quad(-1,0,1),\quad(-1,-1,-1)
\]
has a nonmaximal first vertex with no strictly positive initial ascent. A positive definite dual form still rules out weak ascent, since its trace against a nonzero positive semidefinite Gram is positive. More generally, a positive semidefinite dual matrix of nullity below three suffices for weak arrows. Zero trace against the Gram would force its kernel to contain the three-dimensional coordinate space. The strength of the matrices and the sign used in the tree reduction are separate issues.

\clearpage
NotoriousPyro (\href{https://github.com/lefttosolve2/open-math-agents/pull/271385/files}{PR 271385}, \href{https://github.com/NotoriousPyro/open-math-agents/commit/b0969d7392950a492ce354b96efe10c693cd9d7a}{revision b0969d7}) reports $10\le V_U\le14$ using incidence weights, multiple fans and the radial second moment. We use no certificate from that calculation. The final 24 tree types here use the axial and transverse moments separately, with common multipliers on every spatial arrow. This retains the contribution of intermediate heights. For limitations of convex averaging across unrelated geometries see the \href{https://gist.github.com/Magicalliuning/f20b6d4df06f6f6fc355e90119621360/d6230d6cda2a0488d6741f0524bca44fa912a9bb}{rank} and \href{https://gist.github.com/Magicalliuning/f618fe560c3387be3d94872ef1ff35d7/7fc360646b78c4ace76d3a53be1eecc723e255ae}{parallel-chord} examples (Magicalliuning, 2026). The proof below averages only inside one solid.

\subsection{Fan identities}

Fix $n=10$ labels, let $e_i$ be their coordinate vectors, and define
\[
 s_T=\sum_{i\in T}e_i,\quad Q_T=s_Ts_T^t+\operatorname{diag}(s_T),\quad
 L(d,e)=de^t+ed^t,\quad C_i=L(e_i,e_i-e_{p(i)}).
\]
For each apex $a$, triangulate the facets not containing it using their original vertices. The cones from $v_a$ over these triangles partition the polytope up to null sets. Indeed almost every interior ray exits through the interior of one such triangle. Assign the actual volume fractions $\lambda^a_T$ to the $\binom{9}{3}=84$ four-sets containing $a$, with zero for unused sets. For each $a$ the fractions sum to one.

Let $P$ be an orthogonal projection, possibly the identity. Write $G_P$ for the Gram of the $Pv_i$ and $[F]_D=\tr(FD)$ for symmetric matrices. Let $X$ be uniform on $K-c$, and $m=g-c$. Then
\begin{align}
 \sum_T\lambda^a_T[L(d,s_T)]_{G_P}
 &=8\Big(\sum_i d_i P v_i\Big)\cdot Pm,\label{eq:first}\\
 \sum_T\lambda^a_T[Q_T]_{G_P}&=20\,\E \norm{PX}^2.\label{eq:second}
\end{align}
For barycentric coordinates $\theta_i$ of a uniform point in a tetrahedron the mean of $\prod_i\theta_i^{k_i}$ is $6\prod_i k_i!/(3+\sum_i k_i)!$. This follows by three successive beta integrals on the standard simplex and an affine change of variables. In particular $\E\theta_i=1/4$ and $\E\theta_i\theta_j=(1+\one_{i=j})/20$, proving the identities by linearity. The right side of \eqref{eq:first} has magnitude at most $8\tol R^2\norm{d}_1$. The right side of \eqref{eq:second} is independent of $a$. Every projection of the same fan uses the same spatial fractions, even when projected tetrahedra collapse or overlap.

\subsection{Short trees}

For a root-to-label path of length at most three, write $x,y,z,w$ for the successive vectors, repeating the last if necessary. Expansion gives
\[
 \begin{aligned}
 &\norm{x}^2+4x\cdot w+2y\cdot(y-x)+4z\cdot(z-y)+8w\cdot(w-z)\\
 &\hspace{25mm}=\norm{x-y+2w}^2+\norm{y-2z+2w}^2 .
 \end{aligned}
\]
Hence $x\cdot w\ge-(1+14\tol)R^2/4$. If the height is at most three, the root dot product with each root tetrahedron's vertex sum is at least $(1-42\tol)R^2/4$. Its weighted average is $4x\cdot m\le4\tol R^2$, impossible since $58\tol<1$.

\newpart{Certificates with a uniform margin}\label{s:cert}

Put $G=G_I$ and $E=e_0e_0^t$. For a local symmetric form $F$, and an indicated first-moment direction $d$, use nonnegative multipliers $\alpha_i$ to test
\begin{equation}\label{eq:pd}
  F+\sum_{i>0}\alpha_i C_i-\tol\big(2\sum_{i>0}\alpha_i+8\norm{d}_1\big)E\succ0 .
\end{equation}
Since $[E]_G=R^2$, $G\succeq0$ is nonzero and $[C_i]_G\le2\tol R^2$, this proves
\begin{equation}\label{eq:margin}
                              [F]_G>8\tol R^2\norm d_1 .
\end{equation}
The subtraction charges errors in both the arrows and the reference point, independently of conditioning or small volume. Each local test may use its own multipliers.

\subsection{Unsplit forms}

For one fan use $F=L(d,s_T)$ with the same $d$ for every $T$. Averaging \eqref{eq:margin} contradicts \eqref{eq:first}. For several fans, choose one symmetric matrix $H_a$, scalar $t_a$ and vector $d_a$ for each apex, with $\sum_a t_a=0$. Use
\begin{equation}\label{eq:ordinary}
                F_{aT}=L(d_a,s_T)+2t_a Q_T-H_a,\qquad d=d_a .
\end{equation}
Require $\sum_a H_a\succ0$. Weight \eqref{eq:margin} by $\lambda^a_T$ and sum over $T,a$. The moment terms in \eqref{eq:second} cancel. The first moments cannot exceed the charged costs and the remaining term $-[\sum_a H_a]_G$ is negative. This contradicts the strict inequality.

\subsection{A volume comparison for five trees}

Some tests also use the following relation. For a root tetrahedron candidate $S$, a label $q\notin S$ and $\lambda=\lambda^0_S$, there are nonnegative numbers $r_i,w_i$ on $S$ such that
\begin{equation}\label{eq:volume}
 \sum r_i=1,\qquad\sum w_i=1-\lambda,\qquad
 \lambda v_q=\sum_{i\in S}(r_i-w_i)v_i .
\end{equation}
When $\lambda=0$ use equal probability vectors. Otherwise $S$ is nonflat. Let $b_i$ be the affine coordinates of $v_q$ in $S$. For each $b_i<0$, the cone from $v_q$ to the opposite face has volume $(-b_i)\vol S$, by the determinant formula. These cones lie in the solid, exterior to $S$ except for their bases. Their interiors are disjoint because a ray from $v_q$ first enters $S$ at only one point. Thus $\lambda(1+\sum b_i^-)\le1$, where $b_i^-=\max(0,-b_i)$. Use the positive and negative parts of $\lambda b_i$ and add the same nonnegative vector of total mass $1-\lambda(1+\sum b_i^-)$ to both. This proves \eqref{eq:volume}, also when a geometric point has a repeated label.

\clearpage
For each comparison choose $h,H_+,H_-$, add $L(h,e_q)-H_-$ to \eqref{eq:ordinary} at $(0,S)$ only, and include the local forms
\[
             -L(h,e_i)-H_+,\qquad L(h,e_i)-H_- \qquad (i\in S).
\]
Use $d=0$ for these last forms. Weight them by $r_i,w_i$, respectively. The $h$-terms cancel exactly by \eqref{eq:volume}, even when $m\ne0$. The net matrix contribution is $-H_+-H_-$. Thus the earlier argument works with $\sum_a H_a+\sum(H_++H_-)\succ0$, summing over all comparisons. The use of $d=0$ here does not waive the arrow penalty in \eqref{eq:pd}.

\subsection{Splitting the second moment}

Write $u=v_0/R$, $z_i=u\cdot v_i$, and let $A=zz^t$ and $B$ be the Gram of $v_i-z_i u$. Then $G=A+B$, $A_{00}=R^2$ and the zeroth row and column of $B$ vanish. The two projected versions of \eqref{eq:first} and \eqref{eq:second} hold individually. Only the \emph{sum} of the arrow traces has the upper bound in \eqref{eq:weak}. The two projections can have opposite signs.

Put $x_i=z_i/R\in[-1,1]$. On a closed box with entries $(i,l,r)$ meaning $l\le100x_i\le r$, use
\[
 J_{ilr}=L(e_i-(l/100)e_0,e_i-(r/100)e_0),\qquad
 [J_{ilr}]_A=2R^2(x_i-l/100)(x_i-r/100)\le0 .
\]
For blocks $b=0,1$ choose $H_{ba},t_{ba},d_{ba}$ per apex, with $\sum_a H_{ba}=0$ and $\sum_a t_{ba}=0$ in each block. In block 1 omit index 0 everywhere, equivalently extending the free directions by a zero there. Let
\[
 F_{baT}=H_{ba}+t_{ba}Q_T+L(d_{ba},s_T),\qquad
 D_{aT}=2\sum_{i>0}\alpha_i+8(\norm{d_{0a}}_1+\norm{d_{1a}}_1).
\]
For every candidate in every fan of this box, check the two positive definiteness tests
\begin{align}
 F_{0aT}+\sum_{i>0}\alpha_i C_i+\sum_{ilr}\beta_{ilr}J_{ilr}
                   -\tol D_{aT}E&\succ0,\label{eq:splitA}\\
 \left(F_{1aT}+\sum_{i>0}\alpha_i C_i\right)_{1:9,1:9}&\succ0.\label{eq:splitB}
\end{align}
Here $\alpha,\beta$ are nonnegative, can depend on $a,T$ and the box, and $\alpha$ must be shared. The sum of the traces against $A,B$ is strictly positive because $A\ne0$. Removing the arrow and interval terms gives
\[
 [F_{0aT}]_A+[F_{1aT}]_B>8\tol R^2(\norm{d_{0a}}_1+\norm{d_{1a}}_1).
\]
Weight by the common fractions of each fan and sum. The $H$ and $t$ terms cancel separately in the two blocks and \eqref{eq:first} bounds all remaining terms by the right side. This proves exclusion on the entire closed box.

\newpart{Finite exhaustion and exact arithmetic}\label{s:check}

\runin{Trees}
Encode a leaf by the empty tuple, and each vertex by the lexicographically sorted tuple of its children's encodings. This characterizes rooted unlabelled trees by induction. Generate the trees of size $n$ by all multisets of smaller trees whose sizes sum to $n-1$. In lexicographic order the ten-label list has 719 members, numbered from 0. Number the vertices in preorder. An independent enumeration takes all $\prod_{i=1}^9 i=9!$ arrays with $0\le p(i)<i$, encoding an opening 1 and closing 0 at each vertex and sorting the child words. Every rooted tree admits such a labelling, and the terminating 0 puts a proper initial list before its extensions. Table~\ref{tab:trees} gives the resulting counts.

\begin{center}\small
\captionof{table}{Exhaustion of ten-label rooted trees}\label{tab:trees}
\begin{tabular}{@{}lrrr@{}}
\toprule
Argument & Rooted types & Closed boxes & Matrix tests\\
\midrule
Height at most three & 177 & --- & 0\\
One fan & 411 & --- & 34\,524\\
Several unsplit fans & 107 & --- & 18\,387\\
Split moments & 24 & 99 & 34\,104\\
\midrule
Total & 719 & 99 & 87\,015\\
\bottomrule
\end{tabular}
\end{center}

Of the unsplit cases with several fans, 105 use two fans and two use three, with 17 comparisons in total. Their count is $105(169)+2(253)+17(8)$, including the free matrix sums. There are 94 split two-fan boxes and five three-fan boxes. These give $2\cdot84(94\cdot2+5\cdot3)$ tests. The split checks use one coordinate in 80 boxes and two in 19.

\runin{Continuous coverage}
For each tree and coordinate, collect all box endpoints and $-100,100$. Partition into consecutive closed intervals. Each product of such intervals must be contained in at least one certified box, ignoring restrictions on coordinates absent from a box. The second verifier uses all endpoints and intervening midpoints instead. Membership in any given interval is constant between consecutive endpoints, which proves completeness also at the boundaries. See Fig.~\ref{fig:boxes}.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=0.057cm,y=1cm,font=\small]
\fill[acc!15] (-100,0) rectangle (0,.47);
\fill[ink!11] (0,0) rectangle (100,.47);
\draw[acc,thick](-100,.235)--(0,.235);
\draw[ink,thick](0,.235)--(100,.235);
\foreach \x in {-100,0,10,25,40,55,100}{
  \draw[ink](\x,-.04)--(\x,.51);
  \fill[ink](\x,.235) circle (1.65pt);
  \node[below,inner sep=2pt] at (\x,-.05){\footnotesize $\x$};
}
\node[above,text=acc] at (-50,.52){apices $0,3$};
\node[above,text=ink] at (50,.52){apices $0,3,2$};
\end{tikzpicture}
\caption{The six closed intervals for $100x_3$ in tree 285 (parent word 002345678). Dots mark endpoints. The labels above the line specify the apices}\label{fig:boxes}
\end{figure}

\runin{The margin check}
Before a local subtraction let $M$ denote the integer matrix after clearing denominators and $D$ the corresponding scaled cost. For split forms multiply by $10^4$ and apply the cost only to block 0. The cost is zero for the unmodified checks. With the principal block deleting row and column 0 denoted by $M_{\widehat0}$, the Schur complement gives, for $M\succ0$ and $D>0$,
\[
 M-\tol D E\succ0\quad\Longleftrightarrow\quad
 \tol<\det(M)/(D\det(M_{\widehat0})) .
\]

\clearpage
Eliminating in reverse order gives both determinants by fraction-free elimination \cite{bareiss}. Table~\ref{tab:cost} lists the integer $\lfloor 1/\gamma\rfloor+1$ for the minimum ratio $\gamma$ in each family. The inequalities used in the proof are checked by integer cross multiplication.
\begin{center}\small
\captionof{table}{Smallest determinant ratios $\gamma$ by family and their locations}\label{tab:cost}
\begin{tabular}{@{}lrrl@{}}
\toprule
Forms & $\lfloor 1/\gamma\rfloor+1$ & Tree & Apex and four-set at the minimum\\
\midrule
One fan & 14\,749 &648& $0,\ \{0,4,8,9\}$\\
Several unsplit fans & 7\,592\,296 &347& $0,\ \{0,6,8,9\}$\\
Split, axial & 19\,875\,225 &718& $3,\ \{0,3,8,9\}$\\
\bottomrule
\end{tabular}
\end{center}
The last row occurs at $49\le100x_2\le55$, $-100\le100x_4\le0$. Every reported integer is less than $20\,000\,000$. A second verifier works directly with the shifted forms after multiplication by $20\,000\,000$. It reconstructs the matrices by scalar polarization and tests positivity by successive Schur complements with positive common factors removed. All tests, including those with zero cost, pass. Together with the short-tree argument this excludes every tree satisfying \eqref{eq:weak} and proves Theorem~\ref{t:cut}.

\section{An upper control and the remaining interval}\label{s:end}

Table~\ref{tab:control} reproduces the coordinates from \prog{V14\_integer.json} under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The following check is independent.

\begin{center}\small
\captionof{table}{Integer coordinates of the fourteen vertices from Mattioni \cite{mat}}\label{tab:control}
\begin{tabular}{@{}rrrr@{\hspace{15mm}}rrrr@{}}
\toprule
$i$ & $x$ & $y$ & $z$ & $i$ & $x$ & $y$ & $z$\\
\midrule
0&$-4$&1000&$-1$ &7&181&$-490$&$-12$\\
1&$-477$&638&$-3$ &8&359&$-426$&12\\
2&$-633$&344&$-2$ &9&518&$-295$&$-6$\\
3&$-657$&62&$-4$ &10&630&$-103$&5\\
4&$-577$&$-182$&5 &11&670&128&3\\
5&$-432$&$-355$&$-11$ &12&626&374&2\\
6&$-242$&$-454$&13 &13&474&636&2\\
\bottomrule
\end{tabular}
\end{center}

Test each triple by the signs of all other vertices against its plane. The 24 supporting triangles are strict, exhaust Euler's bound, use all 14 labels and give 36 edges. Coning from every label gives six times the volume $90\,438\,831$ and the same centroid
\[
  g=\left(-\frac{135509395}{51679332},\ \frac{87837359}{90438831},\
                              \frac{1717399}{25839666}\right).
\]
At $c=g$ the chains $6\to5\to\cdots\to0$ and $7\to8\to\cdots\to13\to0$ use genuine edges. The minimum of $-q_{i,p(i)}$ is $23376650239/180877662>129$, whereas $\max_{j\ne0}(-q_{0j})=-14510188636465/40195036<0$. These exact signs prove the upper bound. They do not decide whether any of the three smaller counts is attainable.

\newpart{Reproducibility and scope}\label{s:repro}

The two Base85 files are unchanged from \cite{data}. Strip whitespace, decode Base85 and decompress the XZ stream to read JavaScript Object Notation (JSON). The numerical search for the original multipliers used Clarabel, SciPy and NumPy. No numerical solver, floating-point decision or assumed solver status enters verification. The package includes the following record specifications.

\runin{Unsplit data}
In \prog{trees.b85}, each key is a decimal tree index. Read the number $k$ of apices, the number $\ell$ of comparisons, the $k$ apices starting with 0, then $\ell$ ordered records $(S,q)$ with four entries for the sorted set $S$ and one for $q$. When $k=1$ read only one direction before the multipliers. Otherwise read $k+2\ell$ symmetric matrices in lower-triangular row order, the fan matrices first and then pairs $H_+,H_-$. Read the $k$ directions $d_a$, the $\ell$ directions $h$, and the $k$ numbers $t_a$. For each apex and each lexicographic four-set containing it, read nine arrow multipliers in increasing nonroot order. Finish with nine per auxiliary form in comparison order, positive-part forms before negative-part forms, and increasing labels within each part.

\runin{Split data}
Each record of \prog{split.b85} gives the tree index, parent word, additional apex or list of apices, interval triples, and coefficient stream. For each block in turn read $k-1$ scalars, $k-1$ symmetric matrices and $k$ directions of that block's size. Obtain the last scalar and matrix as negative sums. In the same apex and four-set order read nine shared multipliers and then the interval multipliers in box order. The programs check coverage, nonnegativity and consumption of all records.

\runin{Replay and verification status}
Run \prog{sh verify.sh -{}-local-only} in the linked replication package. The programs \prog{gap.py}, \prog{replay.py} and \prog{control.py} use the Python standard library with the \prog{lzma} module. The reported run used CPython 3.14.4 on Linux. Rejection tests exercise malformed coverage, incorrect signs and an insufficient error budget. The calculations certify finite arithmetic assertions. The reductions, the continuous coverage argument and the packing implication are mathematical proofs in this paper. No end-to-end proof in Lean or other proof assistant is claimed. The result applies to the unrestricted volume model. Euler's formula and minimum degree three give the elementary consequence $V\le2F-4$, hence $F\ge8$ here. We make no priority claim for this consequence and leave the separate face problem open.

\runin{What is new in the checks}
The original files store coefficients for unshifted matrices. The two programs derive the penalties from these coefficients at verification time. Neither a separate list of numerical eigenvalues nor a table of asserted margins is needed. To reproduce the two essential steps of the determinant calculation, eliminate the last remaining row $k$ of a symmetric matrix $M$ by
\[
 M'_{ij}=(M_{kk}M_{ij}-M_{ki}M_{kj})/p,\qquad i,j<k,
\]
starting with $p=1$ and replacing $p$ by the pivot just used. The bordered minor identity makes every division exact. The last two pivots are the denominator minor and full determinant. For the independent test, if $f(x)=x^tMx$, the differences $f(e_i+e_j)-f(e_i)-f(e_j)$ reconstruct the off-diagonal entries of $2M$. A positive last pivot and a positive definite Schur complement are equivalent to a positive definite matrix by completing the square.

\clearpage
\section*{Scope of the estimate}
K. Mulji (\href{https://doi.org/10.5281/zenodo.24897954}{Zenodo 24897954}) reports an eleven-facet mono-unstable solid and a lower bound of ten vertices. The eleven-vertex construction in that work concerns monostability. Here we bound the number of vertices of every mono-unstable solid.

Domokos and L\'angi \cite{robust} study the changes in equilibrium counts caused by varying the reference point or truncating a convex solid. Theorem~\ref{t:cut} gives a uniform bound on the reference-point error for all solids with at most ten vertices. Its simultaneous allowance for errors in directional derivatives is what transfers the obstruction to a larger vertex set. The proof gives sufficient constants. The best such constants and the exact minimum $V_U$ remain open here.

\section*{Statements and Declarations}

\runin{Data availability}
The \href{https://gist.github.com/Magicalliuning/af2535bd0baed6973c4bfbd71dfb6e5d/804b8b8d9a5abf0b9ba8462ad85ac0051ac9f798}{working paper and replication package} (Magicalliuning, revision 804b8b8) include the two compressed inputs of \cite{data}, the exact verifiers, regression tests and the original PDF. The upper control uses the coordinate data in \cite{mat}. Section~\ref{s:repro} describes how to reproduce the computations without a numerical solver.

\runin{Author contribution and AI use}
Liuning Peng directed the search for a bound valid without symmetry assumptions and requested checks against prior work. OpenAI Codex developed the arguments, searched for certificates, wrote both arithmetic verifiers, ran the checks, compared the literature and drafted the text. The verification combines written reasoning with exact computation. No independent human review is claimed.

\end{document}